\documentclass[11pt,letterpaper]{article}
\pdftrailerid{}
\usepackage[T1]{fontenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[hmargin=1.08in,vmargin=1.04in]{geometry}
\usepackage{xcolor}
\definecolor{ink}{HTML}{14465D}
\usepackage[colorlinks=true,allcolors=ink,bookmarksnumbered]{hyperref}
\hypersetup{pdftitle={A positive kernel for four-point FK-Ising connectivities},pdfauthor={Yan Ru Pei}}
\newcommand{\arxiv}[1]{\href{https://arxiv.org/abs/#1}{arXiv:#1}}
\newtheorem{theorem}{Theorem}
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newcommand{\C}{\mathbb C}
\newcommand{\D}{\mathbb D}
\newcommand{\R}{\mathbb R}
\newcommand{\Z}{\mathbb Z}
\newcommand{\E}{\mathbb E}
\newcommand{\dd}{\mathrm d}
\newcommand{\Prob}{\mathbb P}
\newcommand{\one}{\mathbf 1}
\newcommand{\norm}[1]{\left\lVert #1\right\rVert}
\newcommand{\eps}{\varepsilon}

\allowdisplaybreaks[1]
\title{\bfseries A positive kernel for four-point\\ FK-Ising connectivities}
\author{Yan Ru Pei\\[2pt]\small\texttt{yanrpei@gmail.com}}
\date{December 16, 2026}
\begin{document}
\maketitle
\begin{abstract}
Fix two points in the critical planar FK-Ising model. We consider the event that they lie in one cluster and that two further points lie together in a different cluster. Dividing its scaling limit by the product of the two pair densities gives a positive semidefinite kernel in the last two points, with diagonal one. The proof conditions on the first cluster. In each remaining component a Grunsky inequality makes the free Ising two-point ratio an infinitely divisible kernel. We control components pinched by narrow passages and obtain an exponential bound in logarithmic coordinates. The kernel is the characteristic function of a probability on \(\R\times\Z\), the dual of the cylinder. Its projected tails have exponent \(1/8\) and explicit amplitudes in terms of the three-point connectivity constant.
\end{abstract}

\section{One pairing at several shapes}
Consider the critical square-lattice random-cluster model with \(q=2\) and \(p=\sqrt{2}/(1+\sqrt{2})\) in the plane. Denote by \(P(x,y)\) the two-point density and by \(B(a,b;z,w)\) the density for the exact partition \(ab\mid zw\). In the latter event, the two clusters must be distinct. Use the same normalization at every marked site, chosen so that \(P(x,y)=|x-y|^{-1/4}\). Camia and Feng \cite[Theorem 1.1]{CF} give the limits for exact partitions and their conformal covariance. In particular
\[
 K_{a,b}(z,w)=\frac{B(a,b;z,w)}{P(a,b)P(z,w)}
\]
is the limit of the corresponding ratio of lattice probabilities. This quotient removes the site normalization entirely. We set \(K_{a,b}(z,z)=1\). Points at infinity are defined by a change of chart.

The four-spin correlation sums the three pairings and the all-connected term. We study one summand. A single choice of four sites gives the familiar bound \(0\le K\le1\) by cluster deletion. Keeping the first pair fixed yields a constraint across many choices of the other two sites.

\begin{theorem}\label{main}
For distinct \(a,b\) and any finite set of sites \(z_i\) off the fixed pair,
\[
 \sum_{i,j}\overline{v_i}v_j K_{a,b}(z_i,z_j)\ge0
 \qquad(v_i\in\C).
\]
Put \(F(x)=(x-a)/(x-b)\), with the usual convention for a pole at infinity. For \(F(w)/F(z)=e^{t+i\theta}\), \(|\theta|\le\pi\), write \(K_{a,b}(z,w)=b_*(t,\theta)\). Then
\begin{equation}\label{envelope}
 0\le b_*(t,\theta)\le \exp\!\left(-\tfrac18\sqrt{t^2+\theta^2}\right).
\end{equation}
The function \(b_*\) is continuous. Its Fourier transform on \(\R\times(\R/2\pi\Z)\) is nonnegative.
\end{theorem}

For instance the three entries \(u,v,w\) formed from three moving sites must satisfy \(1+2uvw\ge u^2+v^2+w^2\). This test is invariant under a common change of chart. The Fourier variable below is dual to the position of a moving mark. We make no assertion of reflection positivity for a radial transfer operator.

\section{The free correlation in a simply connected domain}
Write \(k_D(x,y)\) for the continuum free-boundary Ising spin correlation in a simply connected proper plane domain \(D\), divided by its whole-plane counterpart. Set its diagonal to one. Take a conformal map \(f:\D\to D\). For \(z,w\in\D\) let
\[
 r=\left|\frac{z-w}{1-\bar z w}\right|,\qquad
 d=\log\frac{1+r}{1-r}.
\]
Thus \(d\) is hyperbolic distance at curvature \(-1\). By the free two-point formula of Chelkak, Hongler and Izyurov \cite[(1.2)--(1.3), Theorem 1.1]{CHI},
\begin{equation}\label{free}
 k_D(f(z),f(w))^8
 =e^{-2d}(1-r^2)
 \left|\frac{(f(z)-f(w))^2}{(z-w)^2 f'(z)f'(w)}\right|.
\end{equation}
Indeed, put the disk points at \(0,r\). The product of conformal radii is \(|f'(0)f'(r)|(1-r^2)\). The free correlation to the eighth power is \((1-r)^4/r^2\) divided by this product. Dividing by the plane value and using disk automorphisms gives \eqref{free}.

\begin{lemma}\label{domain}
For every \(s>0\), \(k_D^s\) is positive semidefinite. Also \(k_D\le e^{-d/4}\). If \(0\notin D\), then
\[
 k_D(x,y)\le \exp(-|\operatorname{Log}(y/x)|/8)
\]
where the logarithm has argument of least absolute value.
\end{lemma}
\begin{proof}
Write \(H(z,w)=\log((f(z)-f(w))/(z-w))\), choosing an analytic branch on the bidisk including its diagonal. Let \(h_{mn}\) be its Taylor coefficients. The classical Grunsky inequality \cite{Duren} gives
\[
 \left|\sum_{m,n\ge1}\sqrt{mn}\,h_{mn}v_mv_n\right|
 \le \sum_{m\ge1}|v_m|^2 .
\]
Indeed the exterior univalent map \(f'(0)/(f(1/\zeta)-f(0))\) gives the same mixed logarithmic coefficients up to the conventional overall sign. Terms in one variable drop out. First use finite sequences and then continuity on \(\ell^2\).

Let \(p(z)=(z^m/\sqrt m)_{m\ge1}\), \(v=p(z)-p(w)\). Summing the logarithmic series gives \(\norm v^2=-\log(1-r^2)\). The logarithm of the modulus in \eqref{free} is the real part of \(2H(z,w)-H(z,z)-H(w,w)\). Consequently
\[
 -8\log k_D(f(z),f(w))=2d+Q(v),\qquad
 Q(v)=\norm v^2+\Re\sum_{m,n\ge1}\sqrt{mn}\,h_{mn}v_mv_n.
\]
The nonnegative real quadratic form \(Q\) gives a squared Hilbert distance, by quotienting its null space and completing.

Hyperbolic distance \(d\) is itself a squared Hilbert distance. Give disk geodesics the invariant measure proportional to
\(\dd\alpha\,\dd\beta/|e^{i\alpha}-e^{i\beta}|^2\) on endpoint pairs. The measure crossing a compact geodesic segment is finite, positive for a segment of positive length, and additive under subdivision, since lines through one point have zero measure. Invariance makes it a constant times length. Normalize that constant to one. The indicators of geodesics separating a fixed base point from each of \(z,w\) then have squared \(L^2\) distance \(d\).

Thus \(-\log k_D\) is a squared distance. The exponential of its negative times \(s\) is positive semidefinite, as follows by factoring out the two diagonal Gaussians and expanding the exponential of the inner product. Dropping \(Q\) yields \(k_D\le e^{-d/4}\). When \(D\) omits zero, Koebe's quarter theorem gives
\[
 (1-|z|^2)|f'(z)|\le4|f(z)|.
\]
Integration along a disk geodesic gives \(|\operatorname{Log}(y/x)|\le2d\). This proves both bounds.
\end{proof}

\section{Free lattice domains cut by a cluster}
We need the free correlation in domains with no regularity at the boundary. A narrow lattice corridor can separate two macroscopic regions in the limit. We first identify the correlation when both points stay in a common limiting component.

\begin{lemma}\label{freeconv}
Let \(V_\delta\) be bounded connected induced square-grid domains of mesh \(\delta\) in a common bounded box, with connected vertex complement. Realize each domain as the interior of the union of its closed vertex squares. Suppose the domains converge in the Carath\'eodory sense from \(x\) to \(D\) containing \(y\ne x\). For lattice approximations to these interior points the free two-point function divided by its plane value converges to \(k_D(x,y)\).
\end{lemma}
\begin{proof}
We pass to disorders to check the lattice boundary conventions of \cite[Section 2 and Definition 3.1]{Primary}. Suppress the mesh index. Let \(E\) be the complement of \(V\), \(J\) the dual sites all four of whose incident primal vertices are in \(V\), and \(L=J^c\). The four-cycles of dual sites surrounding vertices of \(E\) span \(L\). Cycles for adjacent vertices share an edge. Hence \(L\) is connected and remains connected after any one edge is removed.

Every even edge set of \(V\) is the mod-two boundary of a unique subset of \(J\). Extend the edge set by zero and label faces by crossing parity from infinity. Evenness ensures consistency. The faces around each excluded vertex have equal labels, hence label zero by connectivity of \(E\). Conversely every subset of \(J\) gives such an even set.

Join the two marked vertices by a grid path \(\gamma\) in a tube of fixed positive clearance inside \(D\). For small mesh all dual faces adjacent to this path lie in one component \(H\) of \(J\). In the high-temperature expansion, the numerator edge sets with the two odd vertices are obtained by symmetric difference with \(\gamma\). For \(\beta\) the critical coupling, \(\tanh\beta=e^{-2\beta}\). The ratio of the sums with weights
\[
 e^{-2\beta|\partial S\,\triangle\,\gamma|}
 \quad\hbox{and}\quad e^{-2\beta|\partial S|},\qquad S\subset J,
\]
is therefore the dual Ising correlation of two disorders with wired exterior. Here \(\partial S\) denotes the primal edges dual to the cut of \(S\). Flipping bonds across \(\gamma\) affects only \(H\). The other components cancel, and fixing the common exterior spin to plus leaves the ratio unchanged.

The complement of \(H\) is connected without bridges. From any vertex of another component of \(J\), opposite straight rays reach \(L\) by edge-disjoint paths up to first exit. The boundary of \(H\) is one simple dual loop. Indeed an alternating configuration at a square would require disjoint paths connecting each pair of opposite corners outside the square, violating planar separation. Thus the cut consists of disjoint cycles. Since both sides are connected the cut is minimal, so there is just one cycle.

The pixel domain of \(H\) lies inside that of \(V\). Every compact subset of \(D\) can be covered by finitely many interior disks connected by buffered paths to the marked tube. These persist in \(H\) for small mesh. This proves kernel convergence along every subsequence. Apply \cite[Theorem 1.1]{Primary} with two disorders and no spins. The resulting covariant function, including its lattice constant, is identified on regular square approximations by the same duality and \cite[Theorem 1.1 and Section 2.8]{CHI}. Conformal transport gives the ratio \eqref{free} on \(D\).
\end{proof}

\section{The conditional average}
We prove the matrix assertion and \eqref{envelope}. By covariance take the fixed pair at \(0,\infty\) and choose a finite set of desired moving sites \(u_i\in\C\setminus\{0\}\). For large \(R\) take the pair at \(0,R\) and the moving sites at
\[
 x_i=\frac{Ru_i}{R+u_i}.
\]
For finite original marks the actual change of coordinates is \(x\mapsto RF(x)/(R+F(x))\), extended at \(b\) by \(R\). All marked images are finite. The inverse change in the normalized chart, \(x\mapsto Rx/(R-x)\), sends the new sites exactly to \(0,\infty,u_i\). This choice lets us take the mesh limit at fixed \(R\) before sending \(R\) to infinity, without assuming continuity in the moving sites.

\paragraph{Removing the first cluster.}
On the lattice condition on the two fixed sites being connected, then reveal their full cluster \(C\). The configuration on the induced graph off \(C\) has free boundary. By Edwards--Sokal, the conditional probability of connection of \(x_i,x_j\) in this graph is its free spin two-point function. Use zero if either site is missing or the two lie in different components. Divide each off-diagonal entry by the unrestricted plane pair probability for the same sites and put ones on the diagonal. The conditional average of this matrix is exactly the matrix of lattice ratios. One can first exhaust by finite free boxes. There is no infinite critical cluster.

\paragraph{Truncation.}
Restrict the remaining graph to the square of radius \(R/2\) about zero with free exterior. This changes each normalized off-diagonal entry by at most \(O(R^{-\eps})\) for some \(\eps>0\), uniformly over \(C\) for sufficiently small mesh. Here and below we use the crossing and ratio mixing estimates of \cite[Theorem 2.1 and Proposition 2.9]{DM} at criticality.

To see the estimate, explore from the truncation boundary inwards in the larger graph, after revealing the outside. Couple the smaller free law by ordered conditional edge probabilities. Test all edges incident to the explored boundary clusters. Every edge from their union to the untouched graph is closed in both samples. The remaining free laws can thus be sampled identically. Loss of a connection requires both sites to reach the boundary in the larger sample. By domain monotonicity we can bound this event in the full plane.

The moving sites remain in a fixed compact set with positive mutual separation. The last event needs one arm in each of two disjoint small boxes and a crossing from a fixed surrounding square out to radius \(R/2\). Buffered disjoint annuli give the factor \(O(R^{-\eps})\) by dual circuits. The remaining two arm probabilities multiply at bounded cost by ratio mixing. Their product is at most a constant times the plane pair probability. Indeed add surrounding open circuits in the two boxes and connect them by fixed-aspect crossings, then use positive association. This proves the estimate including its normalization.

\paragraph{A deterministic compactness argument.}
The deleted vertices, including the exterior of the truncation square, are connected since \(C\) reaches \(R\). Each remaining component has connected vertex complement. Along any deterministic sequence of deletions and meshes tending to zero, pass to a Hausdorff limit of the closed deleted pixels in a fixed larger square. Include its exterior in the deleted set. In each open complementary component, buffered paths and compact sets persist. Conversely a disk meeting the limiting deleted set cannot be compactly contained in the surviving domains along a subsequence. These facts give Carath\'eodory convergence from each surviving mark. The limiting components are simply connected, since the deleted limit including infinity is connected. For two marks in the same open component Lemma~\ref{freeconv} applies.

We claim the limiting off-diagonal entry is zero for any other pair. To see this, build the deletion one pixel at a time, always adjoining a pixel to the existing exterior. Start with the free square. Stop at the first step at which the hyperbolic distance between the two lattice marks reaches \(M\), counting disappearance or disconnection as infinite distance. Take \(M\) larger than their initial distances for all sufficiently small meshes.

While the distance is at most \(M\), a disk map centered at the first mark has the second preimage at modulus at most \(r_M=\tanh(M/2)\). Its derivative at zero has modulus at least
\[
 |x_i^\delta-x_j^\delta|(1-r_M)^2/r_M
\]
by the growth theorem, where \(x_i^\delta\) are the lattice marks. Distortion and the quarter theorem therefore give a path between them with uniformly positive clearance, including at both endpoints. If the threshold were never reached, such paths in the final domains would put both marks in the same open limiting component. Indeed a compact connected limit of their images retains positive clearance. Thus the threshold is reached.

Immediately before that step the same clearance holds. One attached pixel lies within \(O(\delta)\) of the previous deleted set and cannot break the path. The before and after domains have the same kernel limit along a converging subsequence, containing both marks. Hyperbolic distances converge by normalized disk maps, hence the limiting distance is \(M\). By domain monotonicity the final free correlation is bounded by the one at this stopping domain. Lemmas~\ref{domain} and \ref{freeconv} give a normalized upper limit \(e^{-M/4}\). Let \(M\) increase.

Every subsequential limiting matrix is thus a direct sum of the positive kernels of Lemma~\ref{domain} and isolated diagonal ones. Each limiting domain omits zero, so the entrywise logarithmic bound of that lemma holds as well. For a fixed vector a uniform violation along a sequence of deletions would contradict this compactness conclusion. Hence both inequalities pass to averages. Taking the mesh limit, then \(R\to\infty\), removes the truncation error and sends \(x_j/x_i\) to \(u_j/u_i\). This proves the first two assertions of Theorem~\ref{main}.

\section{The diagonal singularity}
Let \(d_0=1/8\) and let \(c\) be the positive constant for which the all-connected three-point density is
\[
 P_3(x,y,z)=c\,|x-y|^{-d_0}|y-z|^{-d_0}|z-x|^{-d_0}.
\]
This form follows from \cite{CF} in the unit two-point normalization. To identify the amplitude of the Fourier tail, we give the short-distance comparison needed for the four-point density. We use square boxes \(\Lambda_s\) in lattice units.

\begin{lemma}\label{source}
Let \(I,I'\) be nonempty finite subsets of \(\Lambda_s\), and \(T,T'\) nonempty finite subsets outside \(\Lambda_R\), with \(1\le s<R\). Write \(p(I,T)\) for the probability that all sites of \(I\cup T\) belong to one cluster. For sufficiently large \(R/s\),
\[
 \frac{p(I,T)p(I',T')}{p(I',T)p(I,T')}=1+O((s/R)^{\eps})
\]
with \(\eps>0\) and uniform constants.
\end{lemma}
\begin{proof}
Use disjoint blocks of scales between \(s\) and \(R\). In one block take the outermost open circuits \(\eta,\gamma\) surrounding the center in the annuli of radii \((m,2m)\) and \((Lm,2Lm)\) respectively, with \(L\) fixed and sufficiently large. Allow a buffer on both sides. A missing circuit means failure in the test below. Selection of an outermost circuit is measurable from the circuit and its exterior, since intersecting surrounding circuits have an enclosing exterior envelope. Conditional on the exterior down to an open circuit the interior law is wired.

For the wired interior of \(\gamma\) and the whole-plane law respectively put
\[
 \begin{split}
 K(\gamma,\eta)&=\Prob_\gamma^{\rm wired}
   (\eta\text{ selected},\ \eta\longleftrightarrow\gamma),\\
 k(\eta)&=\Prob(\eta\text{ selected},\
                  \eta\longleftrightarrow\partial\Lambda_{3m}).
 \end{split}
\]
There are constants \(0<c_1\le c_2\) independent of both shapes such that
\begin{equation}\label{compare}
 c_1 k(\eta)\le K(\gamma,\eta)\le c_2 k(\eta).
\end{equation}
Indeed the event stopped at \(3m\) has comparable probabilities by ratio mixing \cite[Proposition 2.9]{DM} in the buffer inside \(\gamma\). To extend it, first freeze the edges of \(\Lambda_{2m}\), thereby deciding selection of \(\eta\). In the remaining edges reaching \(3m\) is increasing. Require also a surrounding circuit between \(2.35m\) and \(2.65m\), and a radial crossing from \(2.2m\) to \(\gamma\). Each costs a bounded factor by buffered crossing estimates and conditional positive association. For the radial crossing use a larger box crossing extending beyond \(2Lm\), stopped at \(\gamma\), and wired domination. The added circuit intersects both paths. This proves \eqref{compare} without using positive association conditioned on circuit selection. Integer rounding is harmless by starting at a fixed minimum scale.

Give each block an independent uniform random variable. Call the test a success if both circuits exist, connect, and the number is at most \(c_1 k(\eta)/K(\gamma,\eta)\), using zero at impossible pairs. This test depends only on the block, since a connecting path can be trimmed between the circuits. On the all-connected event, existence of both circuits forces their connection.

Given the exterior down to \(\gamma\), let \(E_T\) mean that all of \(T\) reach \(\gamma\) there, and let \(J_I(\eta)\) be the wired interior probability that every site of \(I\) reaches \(\eta\). The conditional mass of the all-connected event with success is
\[
 \one_{E_T}\sum_\eta c_1 k(\eta)J_I(\eta).
\]
Indeed the two circuit cuts separate the interior tests, and the acceptance probability cancels \(K\). In particular the sum is independent of \(\gamma\).

Take two independent copies. Use at least \(c_3\log(R/s)-c_4\) buffered blocks with disjoint edges. Given either product of connection events and all variables outside one block, the chance of simultaneous success is bounded below. Before imposing the connections the conditional laws are FK with induced boundary conditions. The connections are increasing, so each pair of circuits costs at most a fixed factor by positive association and crossing bounds. The acceptance probability is at least \(c_1/c_2\). Thus under either product the probability of no simultaneous success is \(O((s/R)^\eps)\).

Split the rest of each product mass at the first simultaneous success from outside inwards. Earlier failures are exterior tests. The two displayed sums for \(I,I'\) occur as a symmetric product, so exchanging \(I,I'\) leaves this mass unchanged. Write \(P,Q\) for the two product masses and \(S\) for this common successful mass. With \(e=O((s/R)^\eps)\), both \((1-e)P\le S\le P\) and \((1-e)Q\le S\le Q\) hold. Hence \(1-e\le P/Q\le 1/(1-e)\), even for arbitrarily small connection probabilities.
\end{proof}

\begin{proposition}\label{cusp}
In cylinder coordinates \(h=(t,\theta)\) near zero,
\[
 1-b_*(h)=c^2|h|^{1/8}+O(|h|^{1/8+\eps})
\]
for some \(\eps>0\).
\end{proposition}
\begin{proof}
Work first in a fixed finite chart with \(w\to z\), keeping \(a,b,z\) distinct. In Lemma~\ref{source} take \(I=\{z,w\}, I'=\{z\}, T=\{a,b\}, T'=\{a\}\) at the nearest lattice sites. Take the mesh limit first at fixed separation. The normalizations cancel. The all-connected four-point density is therefore
\[
 A(a,b,z,w)=\frac{P_3(z,w,a)}{P(z,a)}P_3(z,a,b)
 (1+O(|w-z|^\eps)).
\]
Write \(W=P(a,b)P(z,w)\). The four-spin density \(S\) satisfies
\[
 W\le S\le W+P(a,z)P(b,w)+P(a,w)P(b,z)
\]
by the Griffiths and Lebowitz inequalities \cite{Leb}. Each of the two other exact pairings is at most its own product of pair densities by cluster deletion. Edwards--Sokal gives \(S=A+B\) plus these two terms, hence \(B=W-A+O(1)\). Dividing by \(W\) gives
\[
 \frac A W=c^2\left(\frac{|a-b|\,|w-z|}{|z-a||z-b|}\right)^{d_0}
 (1+O(|w-z|^{\eps})),
\]
decreasing \(\eps\) if necessary. The expression in parentheses is \(|\log(F(w)/F(z))|(1+O(|w-z|))\). The term \(O(1)/W\) costs only \(O(|w-z|^{2d_0})\), as required.
\end{proof}

\section{The ordinary Fourier measure}
Simultaneous multiplication of the moving sites in the \(0,\infty\) chart makes this a translation invariant kernel on the cylinder. Proposition~\ref{cusp} gives continuity at its identity. Positivity implies
\[
 |b_*(x+h)-b_*(x)|^2\le 2(1-b_*(h))
\]
by the Gram representation. By Bochner's theorem and \eqref{envelope}, the representing probability \(\mu\) on \(\R\times\Z\) has nonnegative density with respect to Lebesgue times counting measure,
\[
 \frac1{(2\pi)^2}\int_{\R}\int_{-\pi}^{\pi}
 b_*(t,\theta)e^{-i(\xi t+n\theta)}\,\dd\theta\,\dd t .
\]
This completes Theorem~\ref{main}.

\begin{theorem}
Let \(Y=(\xi,n)\) have law \(\mu\), let \(G\) be a centered real Gaussian vector with covariance \(2I_2\), and put \(\alpha=1/8\). For every nonzero real \(2\times2\) matrix \(M\), including rank one,
\[
 \Prob\{|MY|>L\}\sim
 \frac{c^2\,\E |M^{\mathsf T}G|^\alpha}
      {\Gamma(1-\alpha/2)}\,L^{-\alpha}.
\]
\end{theorem}
\begin{proof}
The characteristic function extends periodically in its second variable. Gaussian averaging gives
\[
 \E(1-e^{-s|MY|^2})=\E[1-b_*(\sqrt s\, M^{\mathsf T}G)]
 \sim c^2 s^{\alpha/2}\E |M^{\mathsf T}G|^\alpha .
\]
Use Proposition~\ref{cusp} on a fixed neighborhood, and the Gaussian tail outside. Dividing by \(s\) gives the Laplace transform of the decreasing survival function of \(|MY|^2\). The monotone Laplace Tauberian theorem \cite{BGT} gives the assertion.
\end{proof}

\section*{AI assistance}
AI tools assisted with developing and checking the arguments and with drafting and editing this manuscript. These checks were informal.

\end{document}